\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{array,booktabs}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\T}{^{\mathsf{T}}}
\newcommand{\lean}[1]{\texttt{#1}}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\St}{St}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\cnt}{count}

\title{Integer comparisons and fractional charge:\\ recorded tests, matched counts, and least-cost transfers on networks}
\author{Zhoumin Xie\\[2pt] {\normalsize Independent Researcher}\\[1pt] {\normalsize ORCID 0000-0002-9361-1358}}
\date{5 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We study finite systems of closed histories in which selected pairs of histories are compared with integer strengths. The boundaries of the comparisons span a sublattice of the integer currents; the quotient is a finite group of classes, and a rational field with integer strengths is, modulo one, a character of it. These ingredients are classical. We treat three questions. (1) Reconstruction: for a cyclic group of classes and strengths of full order, the sourced currents are exactly the currents that close in the test recording the reading modulo one; the closing currents determine the fractional readings up to the automorphisms of the group, hence up to sign exactly for the cyclic groups of order $1,2,3,4,6$. (2) Realization: in a ring of $n$ histories, each matched with $k_i$ traversals of the next, the group of classes is cyclic of order $|\prod k_i-1|$ when $\prod k_i\ne1$; it has order three exactly for the total ratios $4$ and $-2$, and the infinite doubling chain with alternating strengths has one field with a common denominator, with values $-1/3$ and $-2/3$. (3) Preparation: on a weighted graph the least support of a transfer with prescribed classes in an abelian group is the least total weight of trees over the partitions of the occupied places into blocks of zero class. The least quadratic cost of integer transfers with boundary prescribed modulo $M$ equals it on every graph exactly for $M=2,3$; if the integer lift is calibrated against the reading, the costs of single edges reduce the ambiguity of (1) to a sign for every denominator; for $M=3$ the number of least supports is the first correction of a partition function. We set the statements beside the charges $2/3$ and $-1/3$ of quarks and lattice results for static quarks; the number three and the integrality of isolated charges enter as premises, and no agreement is claimed. Part of the statements is formalized in Lean~4.
\end{abstract}

\section{Introduction}

In units of the charge of the proton the quarks carry the electric charges $2/3$ and $-1/3$ \cite{GellMann,Zweig}, while no body with a fractional charge has been established in isolation. In the standard theory several structures meet in these facts. The charges are fixed by the electroweak representations and hypercharges, which under stated assumptions on the matter content are constrained by the cancellation of anomalies \cite{BarWiese}. Independently, the centre of the colour group supplies a class modulo three (the weights of $SU(3)$ modulo its roots), and a colour singlet has the class zero. The relation between the two depends on the global form of the gauge group, which is known only up to a quotient by a subgroup of $\Z/6$ \cite{Tong}, and is described today through charges that dynamical matter cannot screen \cite{Morrison,KorenMartin}.

This paper studies a small mathematical model in which fractional readings and classes of currents arise from the same integer data. A \emph{comparison system} (Section~\ref{sec:systems}) has finitely many closed histories at one site and selected pairs of histories that are compared; each comparison has an integer \emph{strength}, the difference of the readings of its two members. The notion comes from a theory of fields generated by comparisons of histories \cite{PaperV}; here it is defined from the beginning, and no proof depends on that work. In standard terms the system is an integer matrix $D$: its cokernel is the group of classes of currents that no comparison sources, a rational field with integer strengths is, modulo one, a character of this group, and the field has denominators. This is classical, and Section~\ref{sec:systems} says where it is found.

We treat three questions.

\emph{Reconstruction} (Section~\ref{sec:test}). How much of a fractional reading is known to an observer who can register only which closed histories return to the initial record? For a cyclic group of classes and strengths of full order, the currents that \emph{close} in the test recording the reading modulo one are exactly the sourced currents (Theorem~\ref{thm:recorded}, Corollary~\ref{cor:equiv}). The closing currents determine the reading up to the automorphisms of the group of classes: up to one sign exactly when that group is cyclic of order $1$, $2$, $3$, $4$ or $6$ (Theorem~\ref{thm:units}). The algebra is elementary; the question is the contribution.

\emph{Realization} (Section~\ref{sec:rings}). In the model that reproduces the observed charges (Section~\ref{sec:model}) the number three is the length of a neutral body and is a premise. We describe the family of \emph{rings of matched counts}, in which each of $n$ closed histories is compared with $k_i$ traversals of the next: the group of classes is cyclic of order $|k_0\cdots k_{n-1}-1|$ when the product is not one (Theorem~\ref{thm:ring}). The order three occurs exactly for the total ratios $4$ (with positive multipliers: two doublings) and $-2$ (which contains the neutral body of three); one lattice may be presented in both ways. The infinite chain of doublings with alternating strengths has exactly one field with a common denominator, with the values $-1/3,-2/3,-1/3,\dots$ (Theorem~\ref{thm:chain}).

\emph{Preparation in space} (Sections~\ref{sec:network} and \ref{sec:cost}). If classes sit at the places of a weighted graph and must be joined by transfers, what is the least support, and when does a cost realize it? The least support of a transfer with prescribed classes in an abelian group is the least total weight of trees over the partitions of the occupied places into blocks of zero class (Theorem~\ref{thm:support}). For integer transfers whose boundary is prescribed modulo $M$ and a quadratic cost, the least cost equals the least support on every graph exactly for $M=2$ and $M=3$ (Theorem~\ref{thm:cost}); for larger $M$ the cost depends on the integer lift, and two natural lifts give two different laws for the cost of a class, both known from lattice gauge theory at strong coupling (Theorem~\ref{thm:lifts}, Proposition~\ref{prop:tension}). If the integer lift is calibrated against the reading, the cost of a single edge reduces the ambiguity left by the closing currents to one sign, for every denominator, and the list $1,2,3,4,6$ returns as the list of moduli for which the cost of a preparation is determined by what the closing currents determine (Theorem~\ref{thm:reconstruct}, Corollary~\ref{cor:join}). In the partition function of integer transfers the least cost and the number of least supports are the two leading terms at large $\beta$ (Theorem~\ref{thm:partition}).

Table~\ref{tab:status} separates, for each statement, the established mathematics from what is done here; where we write that a statement was not found in the literature, this refers to the searches described in Appendix~\ref{app:related} and is not a claim of priority. Section~\ref{sec:charge} applies the results to electric charge and names the physical premises; Section~\ref{sec:limits} lists what is not claimed. We do not derive the number three in the model of Section~\ref{sec:model}, the quantization of charge, or the absence of free quarks. Part of the statements is formalized in Lean~4 with Mathlib; Section~\ref{sec:formal} says exactly which.

\begin{table}[ht]
\centering\small
\caption{Established ingredients and what is done here.}\label{tab:status}
\begin{tabular}{@{}L{0.30\textwidth}L{0.31\textwidth}L{0.33\textwidth}@{}}
\toprule
Statement & Established mathematics & Done here \\
\midrule
Duality, denominators, one reading for a cyclic group (Prop.~\ref{prop:classical}) & universal coefficients; discriminant form; Smith normal form \cite{Hatcher,ConwaySloane,Morrison} & restated for comparison systems \\\addlinespace[3pt]
Readings $1-s/M$, $-s/M$ (Prop.~\ref{prop:model}) & least vectors of $A_{M-1}^{*}$ \cite{ConwaySloane}; charges for $M$ colours \cite{BarWiese} & the model; relation of the two choices of $s$ \\\addlinespace[3pt]
Recorded test (Thm.~\ref{thm:recorded}, Cor.~\ref{cor:equiv}) & Nerode equivalence \cite{Nerode}; derived graphs of voltage graphs \cite{Gross} & sourced currents as closing currents \\\addlinespace[3pt]
Reconstruction up to automorphisms (Thm.~\ref{thm:units}) & automorphisms of finite abelian groups; $\varphi(m)\le2$ (the list of the crystallographic restriction) & the question and its answer for comparison systems \\\addlinespace[3pt]
Rings (Thm.~\ref{thm:ring}); doubling chain (Thm.~\ref{thm:chain}) & cyclic presentations; rationality of periodic $p$-adic expansions \cite{Gouvea}; root lattice $A_2$ & the family; the orders; the field of the chain \\\addlinespace[3pt]
Classes add to zero (Prop.~\ref{prop:gauss}) & Gauss law modulo three \cite{KijowskiRudolph} & restated \\\addlinespace[3pt]
Least support (Thm.~\ref{thm:support}) & $T$-joins \cite{EdmondsJohnson}; constrained forests \cite{GoemansWilliamson}; the procedure over neutral subsets and least trees for $\Z/d$ on the square lattice \cite{Rosicka,Anwar,Jing} & the formula with a proof, for every abelian group and weighted graph (a proof, and this generality, not found) \\\addlinespace[3pt]
Integer cost and support; lifts; tension (Thms.~\ref{thm:cost}, \ref{thm:lifts}, Prop.~\ref{prop:tension}, Cor.~\ref{cor:select}) & strong-coupling flux picture \cite{KogutSusskind}; integer-current form of clock models \cite{HoveSudbo}; tension proportional to $\min(k,M-k)$ at strong coupling \cite{GreensiteOlejnik}; Casimir scaling & exactly the moduli two and three (not found); the two known laws obtained as the costs of two lifts \\\addlinespace[3pt]
Reconstruction by cost; partition function (Thm.~\ref{thm:reconstruct}, Cor.~\ref{cor:join}, Thm.~\ref{thm:partition}) & Laplace's method for a discrete Gaussian sum & statements and proofs (not found) \\
\bottomrule
\end{tabular}
\end{table}

\section{Comparison systems}\label{sec:systems}

\begin{definition}
A \emph{comparison system} consists of $n$ closed histories $e_1,\dots,e_n$ at one site (\emph{loops}) and $r$ selected comparisons. A \emph{history} is a word in the loops; its \emph{count} is the vector in $\N^n$ of the numbers of traversals. A \emph{current} is an element of $\Z^n$. A comparison is a pair of histories $(p,q)$; its \emph{boundary} is the current $\cnt(p)-\cnt(q)$. The boundaries are the columns of the integer matrix $D\in\Z^{n\times r}$. A \emph{field} with values in an abelian group $B$ assigns a value to each loop, that is, it is an additive map $a:\Z^n\to B$; the \emph{reading} of a current $x$ is $a(x)$, and the \emph{strength} of $a$ on a comparison is its reading of the boundary. The strengths of $a$ form the vector $D\T a\in B^r$. A current is \emph{sourced} if it lies in $R=D\Z^r$; the group of \emph{classes} is $\Z^n/R=\coker D$. A field is \emph{flat} if all its strengths vanish.
\end{definition}

A dictionary for the reader who prefers standard terms: the system is the two-dimensional complex with one vertex, $n$ loops and $r$ faces; a current is a $1$-cycle; a sourced current is a boundary; a class is an element of the first homology; the strengths of a field are its coboundary. The following facts are the universal coefficient theorem for this complex \cite[Section~3.1]{Hatcher}, written out in the form used later.

\begin{proposition}[classical]\label{prop:classical}
Let $D\in\Z^{n\times n}$ be nonsingular.
\begin{enumerate}[label=(\alph*)]
\item For integer strengths $F\in\Z^n$ there is exactly one rational field with these strengths, $a=D^{-\mathsf{T}}F$. Its reading of a current $x$ is $F\T D^{-1}x$; it is an integer for every sourced current, and modulo $\Z$ it depends only on the class of $x$ in $\Z^n/D\Z^n$ and on the class of $F$ in $\Z^n/D\T\Z^n$.
\item The pairing $\langle F,x\rangle=F\T D^{-1}x \bmod \Z$ of $\Z^n/D\T\Z^n$ with $\Z^n/D\Z^n$ is perfect: $x$ is sourced exactly when $\langle F,x\rangle=0$ for all $F$, and $F$ is the strength vector of an integer field exactly when $\langle F,x\rangle=0$ for all $x$.
\item The least $m\ge 1$ for which $m\,a$ is an integer field is the order of the class of $F$.
\item There are strengths $F$ whose field has integer readings exactly on the sourced currents if and only if $\Z^n/D\Z^n$ is cyclic; these $F$ are the ones whose class has the order $|\det D|$.
\item The flat fields with values in $B$ are $\Hom(\Z^n/D\Z^n,B)$; a group $B$ without torsion has none but zero.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $D\T a=F$ has the unique solution $a=D^{-\mathsf{T}}F$, and $a(x)=a\T x=F\T D^{-1}x$. If $x=Dy$ then $a(x)=F\T y\in\Z$; if $F=D\T A$ with $A$ integer then $a(x)=A\T x\in\Z$. (b) If $F\T D^{-1}x\in\Z$ for all $F\in\Z^n$ then $D^{-1}x\in\Z^n$, so $x\in D\Z^n$; symmetrically for $F$. (c) $m\,a$ is integer exactly when $mF\in D\T\Z^n$. (d) By (b), $x\mapsto\langle F,x\rangle$ is a homomorphism of the group of classes into $\Q/\Z$. It is injective for some $F$ exactly when the group is cyclic, because the finite subgroups of $\Q/\Z$ are cyclic, and the injective characters of a cyclic group of order $|\det D|$ are the generators of its dual group. (e) A field is flat when it vanishes on $R$.
\end{proof}

For an integer matrix of any shape, the torsion subgroups of $\coker D$ and $\coker D\T$ are paired perfectly in the same way, by the Smith normal form; this is how groups of charges that dynamical matter does not screen are computed from intersection matrices in \cite[Section~3.3]{Morrison}. The other statements need care then: a rational field need not be unique, and free summands carry flat integer fields (for $D=(3,0)\T$ the fields $(1/3,t)$ all have the strength $1$). In (d) the group must be finite.

\begin{example}[three closed histories]\label{ex:three}
Let $n=3$ with the comparisons of boundaries $e_1-e_2$, $e_2-e_3$ and $e_1+e_2+e_3$ (the third compares the history $e_1e_2e_3$ with the empty history). Then $\det D=3$, the sourced currents are those with $3\mid x_1+x_2+x_3$, and for the strengths $(1,0,0)$ the unique rational field is $(2/3,-1/3,-1/3)$. No integer field has these strengths. The reading of a current is an integer exactly when the current is sourced.
\end{example}

\section{A neutral body of length \texorpdfstring{$M$}{M}}\label{sec:model}

Example~\ref{ex:three} uses one group of order three in two roles, as the number of histories and as the length of the third comparison. The following model separates them.

\begin{definition}\label{def:model}
Let the loops be \emph{kinds} of two types, $n_1\ge1$ kinds of the first type and $n_2\ge1$ of the second, and let $M\ge1$ and $0\le s\le M$ be integers. The comparisons are: any two kinds of the same type, with strength $0$; one kind of the first type with one of the second, with strength $1$; and one \emph{neutral body}, a history with $s$ traversals of kinds of the first type and $M-s$ of the second, compared with the empty history, with strength $0$.
\end{definition}

\begin{proposition}\label{prop:model}
In the system of Definition~\ref{def:model} the sourced currents are those whose total $\sum_i x_i$ is divisible by $M$, the group of classes is cyclic of order $M$ for every number of kinds, and the unique rational field has the value $1-s/M$ on each kind of the first type and $-s/M$ on each kind of the second. A current with $b$ units of the first type among $N$ units in all (units counted with sign) has the reading
\[
Q=b-\frac{s}{M}\,N ,
\]
which is an integer exactly when $M/\gcd(s,M)$ divides $N$; for $s$ prime to $M$, exactly when the current is sourced. A body of $M$ units with $b$ of the first type has $Q=b-s$. The sum of the squares of the readings of the $M$ units of the neutral body is $s(M-s)/M$; among $1\le s\le M-1$ it is least, equal to $(M-1)/M$, for $s=1$ and $s=M-1$, and these two cases are exchanged by the change of sign of the field together with the exchange of the types.
\end{proposition}

\begin{proof}
The boundaries of the comparisons of two kinds span the currents of total zero, and the boundary of the neutral body has the total $M$; so $R=\{x:M\mid\sum x_i\}$ and $x\mapsto\sum x_i \bmod M$ identifies the classes with $\Z/M$. A field with the given strengths is constant on each type, with values $q_1,q_2$ satisfying $q_1-q_2=1$ and $sq_1+(M-s)q_2=0$, hence $q_2=-s/M$ and $q_1=1-s/M$. Then $Q=bq_1+(N-b)q_2=b-sN/M$. The sum of squares is $s(1-s/M)^2+(M-s)(s/M)^2=s(M-s)/M$, and $s(M-s)-(M-1)=(s-1)(M-s-1)\ge0$.
\end{proof}

The reading records $M/\gcd(s,M)$ classes, which may be fewer than the $M$ classes of the system: for $M=6$ and $s=2$ the readings are again $2/3$ and $-1/3$, and a current of three units has an integer reading without being sourced. If the neutral body contains both types, $0<s<M$, and has the length three, then $s\in\{1,2\}$ and the readings are $2/3$ and $-1/3$ up to the exchange of the types with the change of sign, for any number of kinds; for the six known kinds with three of each type this is the field $(2/3,2/3,2/3,-1/3,-1/3,-1/3)$. (Without the condition that both types occur, $s=0$ and $s=3$ give the integer readings $(1,0)$ and $(0,-1)$.) For $M\ge4$ a selection of $s$ is needed; the least sum of squares selects $s=1$, in agreement with the least vectors of the classes of the dual root lattice $A_{M-1}^{*}$ modulo $A_{M-1}$, whose squared norms are $k(M-k)/M$ \cite[Chapter~4, Section~6.1]{ConwaySloane}.

\begin{remark}[what is put in]\label{rem:putin}
The readings are the solution of the linear equations $q_1-q_2=1$ and $sq_1+(M-s)q_2=0$, which state the answer. The model does not derive the number three. Nor do the charges of the bodies select it: for $s\le M-1$ bodies of $M$ units with the charges $1$ and $0$ exist for every $M$, namely those with $b=s+1$ and $b=s$. This agrees with the generalization of the standard theory to $M$ colours considered in \cite{BarWiese}, in which, with the lepton sector kept, the cancellation of anomalies requires the charges $\tfrac12(\tfrac1M+1)$ and $\tfrac12(\tfrac1M-1)$ and the proton and the neutron keep the charges $1$ and $0$ for every odd $M$: these are the readings of Proposition~\ref{prop:model} with $s=(M-1)/2$. That value and the value of least norm, $s=1$, coincide exactly for $M=3$.
\end{remark}

\begin{remark}[how special the comparisons are]
Among the $3^9$ integer matrices $D$ with entries in $\{-1,0,1\}$ (three comparisons of three histories, each comparison traversing each history at most once on each side), $576$ have determinant $\pm3$. With a unit strength on one comparison they give, up to the order of the three readings and with the sign kept, ten patterns of thirds; the pattern $(2/3,-1/3,-1/3)$ occurs in $144$ of the $1728$ cases, and so does its negative. With two histories and such entries, thirds do not occur.
\end{remark}

\section{The recorded test}\label{sec:test}

In \cite{PaperV} the sites of a system are obtained from a test of histories. We recall the notion in the form needed.

\begin{definition}
Let $W$ be the set of words in the letters $e_1,\dots,e_n$. A \emph{test} is a map $\omega$ from $W$ to a set of outcomes. Two words $p,q$ are \emph{equivalent} if $\omega(pv)=\omega(qv)$ for every word $v$; the classes are the \emph{sites} of the test, and a letter acts on the sites by $[p]\mapsto[pe_i]$. For a field $A:\Z^n\to B$, the \emph{recorded test} has $\omega(p)=A(\cnt(p))$, the reading of $p$. A current $x$ \emph{closes} in the test if $x=\cnt(p)-\cnt(q)$ for two equivalent words $p,q$.
\end{definition}

The equivalence is that of Nerode for automata \cite{Nerode}. The graph of sites of the recorded test is the part reached from the initial site of the derived graph of the one-vertex graph with the voltages $A(e_i)$ \cite{Gross}; when the image of $A$ is finite it is the whole derived graph over the image. A current closes when it is the boundary of a comparison of two histories that the test cannot tell apart, now or later.

\begin{theorem}[the recorded test]\label{thm:recorded}
Let $A:\Z^n\to B$ be a field.
\begin{enumerate}[label=(\alph*)]
\item Two words are equivalent in the recorded test exactly when their readings are equal. The sites are the readings of words; when the image of $A$ is finite they are all of the image, and their number is $|\Z^n/\ker A|$.
\item A current closes in the recorded test if and only if it lies in $\ker A$; every element of $\ker A$ is the boundary of one comparison of equivalent histories. A closed history returns from a site to the same site exactly when its current lies in $\ker A$.
\item On the graph of sites the field is the difference of a label: the label of a site is its reading.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The reading is additive, $A(\cnt(pv))=A(\cnt(p))+A(\cnt(v))$; so equal readings have equal futures, and the empty continuation separates unequal readings. The readings of words form the monoid generated by the $A(e_i)$, which is a group when it is finite. (b) If $p,q$ are equivalent, $A(\cnt(p)-\cnt(q))=0$ by (a). Conversely, let $A(x)=0$ and write $x=x^+-x^-$ with $x^\pm\in\N^n$ the positive and negative parts. Words $p,q$ with the counts $x^+,x^-$ have equal readings, hence are equivalent, and $x=\cnt(p)-\cnt(q)$. A closed history with current $x$ leads from the site with reading $t$ to the site with reading $t+A(x)$. (c) is (a).
\end{proof}

\begin{corollary}[sourced currents close]\label{cor:equiv}
Let $D$ be nonsingular with a cyclic group of classes, let $F$ be strengths whose class has the order $m=|\det D|$, and let $a$ be the rational field of $F$. For a current $x$ the following are equivalent: (i) $x$ is sourced; (ii) its class is zero; (iii) its reading $a(x)$ is an integer; (iv) $x$ closes in the test that records the reading modulo one; (v) every flat field with values in $\Q/\Z$ reads zero on $x$; (vi) the phase $\exp(2\pi i\,a(x))$ is $1$. The recorded test has $m$ sites.
\end{corollary}

\begin{proof}
(i)$\Leftrightarrow$(ii) is the definition, (ii)$\Leftrightarrow$(iii) is Proposition~\ref{prop:classical}(d), (iii)$\Leftrightarrow$(iv) is Theorem~\ref{thm:recorded}(b) for $A=a \bmod \Z$, (ii)$\Leftrightarrow$(v) is Proposition~\ref{prop:classical}(e) because $\Q/\Z$ separates the elements of a finite abelian group, and (vi) restates (iii). The number of sites is $|\Z^n/\ker A|=m$.
\end{proof}

The corollary applies to Example~\ref{ex:three} and, after a choice of independent comparisons with the same span, to the model of Section~\ref{sec:model} with $s$ prime to $M$. For $M=3$ the recorded test has three sites, every loop acts on them as the same cyclic shift, and the sourced currents $\{3\mid\sum x_i\}$ are the boundaries of the comparisons of that test. Three remarks on what this says. First, the record determines the subgroup $R$ of sourced currents; it does not determine the individual comparisons or their strengths ($D=(3)$ and $D=(6\ \,9)$ have the same $R$). Second, both hypotheses are needed: for $D=\operatorname{diag}(3,3)$ no single reading has the sourced currents as its kernel, and for $D=(3)$ with $F=3$ every current closes. Third, every current has a definite record, namely one of the $m$ sites; the sourced currents are those whose record is the initial one. The fractional part of the reading is itself a flat field with values in $\Q/\Z$: the strengths reduced modulo one vanish and do not see it, whereas the integer strengths together with $D$ determine it.

The hypothesis of cyclicity disappears if the class itself is recorded. Let $C=\Z^n/R$ be any finite group of classes and let the test record the class of a history; by Theorem~\ref{thm:recorded} its closing currents are exactly the sourced ones and it has $|C|$ sites. What the closing currents determine is described by the next theorem.

\begin{theorem}[what the closing currents determine]\label{thm:units}
Let $C$ be a finite abelian group and let $A,A':\Z^n\to C$ be surjective with the same kernel. Then $A'=\theta\circ A$ for an automorphism $\theta$ of $C$, and every $\theta\circ A$ has the kernel of $A$. The automorphisms of $C$ are only $\pm1$ if and only if $C$ is cyclic of order
\[
m\in\{1,2,3,4,6\}.
\]
In particular two fields $A,A':\Z^n\to\Q/\Z$ with the same kernel have the same image $\tfrac1m\Z/\Z$ and satisfy $A'=uA$ for a unit $u$ of $\Z/m$; the closing currents determine the reading modulo one up to sign exactly for $m\in\{1,2,3,4,6\}$.
\end{theorem}

\begin{proof}
Both maps induce isomorphisms of $\Z^n/\ker A$ onto $C$, which differ by an automorphism. If $C$ is cyclic of order $m$, its automorphisms are the multiplications by the units of $\Z/m$, whose number is Euler's $\varphi(m)$, and $\varphi(m)\le2$ exactly for the listed $m$: if $m\ge5$ is odd, $2$ is a unit other than $\pm1$; if $m=4c$ with $c\ge2$, $2c+1$ is one; if $m=2b$ with $b\ge5$ odd, $b+2$ is one. If $C$ is not cyclic, write $C=\Z/c_1\oplus\Z/c_2\oplus C'$ with $c_1>1$ and $c_1\mid c_2$; then $(x,y,z)\mapsto(x,\,y+(c_2/c_1)x,\,z)$ is an automorphism that sends $(1,0,0)$ to $(1,c_2/c_1,0)\ne\pm(1,0,0)$. For fields with values in $\Q/\Z$ the image is a finitely generated subgroup of $\Q/\Z$, hence cyclic, and it is the unique subgroup of its order.
\end{proof}

In words: an observer who can register only which closed histories return, equivalently which bodies have an integer reading, knows the fractional parts of the readings of all kinds up to the common change of sign when the group of classes is cyclic of order $2$, $3$, $4$ or $6$, and does not know them otherwise. For the denominator five, the readings $(1/5,2/5)$ and $(2/5,4/5)$ of two kinds have the same integral bodies. The algebra is that of the faithful characters of a cyclic group, and the list is the one of the crystallographic restriction, for the same reason ($\varphi(m)\le2$). Only fractional parts are determined: modulo one, $2/3$ and $-1/3$ are the same reading. If the records themselves could be told apart as elements of $\Q/\Z$, no ambiguity would remain; Section~\ref{sec:cost} shows that a cost reduces it to the sign, for every order.

\begin{example}[the test that counts modulo $M$]
The test whose outcome is the number of letters modulo $M$ is the recorded test of $A(x)=\sum x_i \bmod M$. It has $M$ sites, its closing currents are those with $M\mid\sum x_i$, and the comparisons of Definition~\ref{def:model} are comparisons of equivalent histories of this test whose boundaries span them.
\end{example}

\begin{remark}[two primes]\label{rem:two}
If the group of classes is $\Z/2\oplus\Z/3$ it is cyclic of order six, and one reading with the denominator six detects every class; for $\Z/3\oplus\Z/3$ no single reading does. If a comparison whose boundary has the class of order two is added to the former, the readings that remain integral on the sourced currents are the even multiples: the surviving fractional readings are thirds.
\end{remark}

\begin{remark}[ordered values]\label{rem:ordered}
If the values lie in a group that need not commute, the flat fields of Example~\ref{ex:three} modulo changes of frame are the conjugacy classes of elements of order dividing three, since the comparisons identify the three loops and make the cube trivial: the quotient of the free group is again $\Z/3$. This depends on the comparisons as histories and not only on their boundaries. Two loops $g,h$ with the comparisons of $ggg$ with $hhh$ and of $ghgh$ with $ggg$ have the boundaries $(3,-3)$ and $(-1,2)$, of determinant three; but the group $\langle g,h\mid g^3=h^3=(gh)^2\rangle$ is $SL(2,3)$, of order $24$ (the matrices $\bigl(\begin{smallmatrix}0&1\\2&1\end{smallmatrix}\bigr)$ and $\bigl(\begin{smallmatrix}0&2\\1&1\end{smallmatrix}\bigr)$ over the field of three elements satisfy the relations and generate it). Passing to counts discards the order of the actions.
\end{remark}

\section{Rings of matched counts}\label{sec:rings}

We now describe systems in which the order of the group of classes is computed from multipliers.

\begin{theorem}[ring]\label{thm:ring}
Let $e_0,\dots,e_{n-1}$ be loops and $k_0,\dots,k_{n-1}$ integers with $K=k_0\cdots k_{n-1}\ne1$. Let the comparisons have the boundaries $e_i-k_ie_{i+1}$ (indices modulo $n$): for $k_i\ge0$ the loop $e_i$ is compared with $k_i$ traversals of $e_{i+1}$, and for $k_i<0$ the history $e_ie_{i+1}^{|k_i|}$ is compared with the empty history. Then $|\det D|=|K-1|$, the group of classes is cyclic of order $|K-1|$ and is generated by the class of any loop, and for integer strengths $F_i$ the unique rational field is
\[
a_i=-\frac{1}{K-1}\sum_{j=0}^{n-1}F_{i+j}\,k_ik_{i+1}\cdots k_{i+j-1}.
\]
\end{theorem}

\begin{proof}
The strengths are $a_i-k_ia_{i+1}=F_i$; their matrix is $D\T=I-\operatorname{diag}(k)\Pi$ with $\Pi$ the cyclic shift. For $n=1$ it is $(1-k_0)$. For $n\ge2$ only the identity and the $n$-cycle contribute to the determinant: $1+(-1)^{n-1}\prod(-k_i)=1-K$. In the group of classes $e_i=k_ie_{i+1}$, so $e_{i+1}=k_{i+1}\cdots k_{i+n-1}\,e_i$ and every loop is a multiple of every other; the group is cyclic, of order $|\det D|$. Iterating $a_i=F_i+k_ia_{i+1}$ around the ring gives $a_i=\sum_{j<n}F_{i+j}k_i\cdots k_{i+j-1}+Ka_i$.
\end{proof}

\begin{corollary}[the order three]\label{cor:four}
The group of classes of a ring has order three exactly when $K=4$ or $K=-2$. With positive multipliers: exactly when $K=4$, that is, up to steps with the multiplier one, two doublings or one quadrupling. A ring of $n$ doublings has the order $2^n-1$: three for $n=2$, seven for $n=3$.
\end{corollary}

The order of the group is to be distinguished from the denominators of a particular field. The group has a character of order three exactly when $3\mid K-1$ (one loop with $k_0=7$ and the strength $2$ has the field $-1/3$, in a group of order six), and the denominators of a given field are the order of the class of its strengths (two doublings with the strengths $(1,1)$ have the integer field $(-1,-1)$).

The case $K=-2$ contains the model of Section~\ref{sec:model}. With one loop, the neutral body of $M$ units is the comparison of $e\,e^{M-1}$ with the empty history: a ring with $n=1$ and $k_0=1-M$, of order $M$. So, within the family of rings, the order three has the two forms given by the solutions of $|K-1|=3$: the ratio $-2$, which is the neutral body of three, or in other words the fact that two units together have the class of one opposite unit; and the ratio $4$, which for positive multipliers is two doublings. The two forms are presentations and need not be different lattices: the system of Example~\ref{ex:three} has the same sourced currents as the ring with the multipliers $(1,1,-2)$ and as the ring with the multipliers $(1,1,4)$ (Example~\ref{ex:doubling}).

\begin{example}[two doublings]\label{ex:doubling}
For $n=2$ and $k_0=k_1=2$ the boundaries are $e_0-2e_1$ and $e_1-2e_0$; the matrix is, up to sign and the order of the rows, the Cartan matrix of the root system $A_2$, so that this system is again the weights and roots of $SU(3)$, in the basis of the fundamental weights. The sourced currents are those with $3\mid 2x_0+x_1$; the two loops have opposite classes. The strengths $(0,-1)$ give the field $(2/3,1/3)$, and $(1,0)$ gives $(-1/3,-2/3)$: the two magnitudes $1/3$ and $2/3$ have the ratio two, because a comparison of zero strength between a loop and two traversals of the other says that one reading is twice the other. The field of Example~\ref{ex:three} is that of the ring with the multipliers $(1,1,-2)$ and the strengths $(1,0,1)$, and also that of the ring with the multipliers $(1,1,4)$ and the strengths $(1,0,-3)$; the sourced currents of the three systems are the same.
\end{example}

In the ring of two doublings the number three is $2^2-1$; what is assumed is that a closed history is matched with two traversals of another, twice around. As actions, $g\equiv hh$ and $h\equiv gg$ give $g\equiv gggg$, so that every additive reading $f$ that respects the two comparisons, in particular every flat field, has $3f(g)=0$. The monoid $\langle g\mid g=g^4\rangle$ has four elements: the history $ggg$ is not equivalent to the empty one, whereas in the model of Section~\ref{sec:model} the neutral body is compared with the empty history. The two forms thus differ as tests of histories, although their boundaries may span the same lattice.

\begin{theorem}[the infinite doubling chain]\label{thm:chain}
Let $F_0,F_1,\dots$ be integers in $\{0,1\}$ and consider rational sequences with $a_i-2a_{i+1}=F_i$ for all $i\ge0$.
\begin{enumerate}[label=(\alph*)]
\item There is at most one solution with a common denominator, and there is one if and only if the strengths are eventually periodic. If $p$ is a period of the tail, then $(2^p-1)a_i\in\Z$ for every $i$.
\item For the strengths $1,0,1,0,\dots$ the solution with a common denominator is $a_i=-1/3$ for even $i$ and $a_i=-2/3$ for odd $i$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Two solutions differ by $b_i=b_0/2^i$, which has unbounded denominators unless $b_0=0$. Let $\delta a_i\in\Z$ for all $i$. From $a_0-\sum_{i<j}2^iF_i=2^ja_j$ the number $a_0$ is the $2$-adic integer $\sum_i2^iF_i$, and likewise $a_i=\sum_{j}2^{j}F_{i+j}$; a $2$-adic integer is rational exactly when its digits are eventually periodic \cite{Gouvea}, so the strengths are eventually periodic. Conversely let $F_{i+p}=F_i$ for $i\ge i_0$. For $i\ge i_0$ put $a_i=-(\sum_{j<p}2^jF_{i+j})/(2^p-1)$; then $a_i-2a_{i+1}=(-F_i+2^pF_{i+p})/(2^p-1)=F_i$. For $i<i_0$ put $a_i=F_i+2a_{i+1}$ downwards. All $a_i$ are integer multiples of $1/(2^p-1)$. (b) By (a) with $p=2$: $-(1+0)/3$ and $-(0+2)/3$. Directly: two steps give $3a_0+1=4(3a_2+1)$, hence $3a_0+1=4^j(3a_{2j}+1)$; if $\delta a_i\in\Z$ for all $i$, the integer $\delta(3a_0+1)$ is divisible by every power of four and vanishes.
\end{proof}

The group of classes of the infinite chain is $\Z[1/2]$, which has no torsion: the thirds are not classes of currents here. The denominator three is the order of the class of the strengths modulo the strengths of integer fields, which is the element $\sum2^iF_i$ of $\Z_2/\Z$ (the $2$-adic integers modulo the integers); every finite part of the chain has integer fields for all integer strengths. The system of (b) is the one used in \cite{PaperV} to show that an infinite system of comparisons can have integer strengths and no integer field; the theorem gives its only rational field with a common denominator. The statement is a short consequence of the classical criterion for $p$-adic expansions; what is added is its reading as a field with a common unit along an infinite system of comparisons.

\section{A network of places: the least support}\label{sec:network}

Let $G=(V,E)$ be a finite connected graph with positive weights $w_e$ and a fixed orientation of the edges, and let $C$ be an abelian group. A \emph{configuration} is a map $\tau:V\to C$; a \emph{transfer} is a map $j:E\to C$ (a $1$-chain with coefficients in $C$), with the boundary $(\partial j)(v)=\sum_{e\text{ out of }v}j_e-\sum_{e\text{ into }v}j_e$. Its \emph{support} is $\supp j=\{e:j_e\ne0\}$, of weight $w(j)=\sum_{e\in\supp j}w_e$. In the terms of Section~\ref{sec:systems}, each place carries a copy of a comparison system with the group of classes $C$, and a transfer of a loop along an edge from $v$ to $v'$ is the comparison of ``the loop at $v$, then the step'' with ``the step, then the loop at $v'$'', whose boundary is the difference of the two copies of the loop; a configuration $\tau$ can be prepared by transfers when $\tau=\partial j$. (We say \emph{place} for a vertex, since \emph{site} is used for a class of histories.)

\begin{proposition}[known]\label{prop:gauss}
A configuration is the boundary of a transfer if and only if $\sum_{v}\tau(v)=0$. The total of $\tau$ over a set $S$ of places is the total of $\pm j_e$ over the edges between $S$ and its complement.
\end{proposition}

\begin{proof}
Each edge contributes $j_e$ and $-j_e$ to the total over $V$, and the edges inside $S$ cancel in the total over $S$. Conversely, on a spanning tree let $j_e$ be the total of $\tau$ over the side of $e$ that contains its tail, and let $j$ vanish off the tree.
\end{proof}

This is the Gauss law with values in $C$; for the lattice form of quantum chromodynamics and the group $\Z/3$ it is derived in \cite{KijowskiRudolph}. For a set $S\subseteq V$ let $\St(S)$ be the least weight of a connected set of edges whose vertices include $S$ (a least tree joining $S$; zero if $S$ has at most one element).

\begin{theorem}[least support]\label{thm:support}
Let $\tau$ be a configuration of total zero and $L(\tau)=\min\{w(j):\partial j=\tau\}$. Then
\[
L(\tau)=\min\ \sum_{i}\St(S_i),
\]
the minimum being over the partitions $\{S_i\}$ of the occupied places $\{v:\tau(v)\ne0\}$ into blocks with $\sum_{v\in S_i}\tau(v)=0$. Every transfer of least support is supported on a forest, and it is determined by its support.
\end{theorem}

\begin{proof}
The minimum $L$ exists because there are finitely many supports. Let $\{S_i\}$ be such a partition and $T_i$ a tree of weight $\St(S_i)$ joining $S_i$. By Proposition~\ref{prop:gauss} applied to $T_i$ there is a transfer $j_i$ supported in $T_i$ with boundary the restriction of $\tau$ to $S_i$. Then $j=\sum_ij_i$ has $\partial j=\tau$ and $w(j)\le\sum_i\St(S_i)$, whether or not the trees overlap. Conversely, let $\partial j=\tau$. Each connected component $H$ of the graph $(V,\supp j)$ has $\sum_{v\in H}\tau(v)=0$ by Proposition~\ref{prop:gauss}. The occupied places in the components therefore form a partition into blocks of zero class, and the edges of each component join its block; so $\sum_i\St(S_i)\le w(j)$. If the support of $j$ contains a cycle, subtracting the circulation around it that cancels $j$ on one of its edges keeps the boundary and removes an edge; so a least support is a forest, and on a tree the values are fixed by the totals of $\tau$ on the two sides of each edge.
\end{proof}

The quantity $L(\tau)$ is known in several special forms. For $C=\Z/2$ it is the least weight of a $T$-join, $T$ being the set of occupied places, which is a least perfect matching of $T$ for the distance \cite{EdmondsJohnson}; there pairs suffice, whereas for every group with more than two elements blocks of more than two places are needed. A set of edges $H$ supports a transfer with boundary $\tau$ exactly when it meets every cut $\delta(S)$ for which the total of $\tau$ over $S$ is not zero; this requirement on cuts vanishes on $V$, is symmetric and satisfies the maximum condition, so that the problem is one of the constrained forest problems of \cite{GoemansWilliamson}; the theorem is an explicit form of its optimum. For $C=\Z/3$ and unit weights it is the problem of minimum-weight decoding of the three-state surface code, where the occupied places are the syndrome, three equal charges may fuse, and matching therefore does not suffice \cite{Jing}; for codes with $d$ states it is said in \cite{Anwar} that the lowest-weight correction requires a minimization over a hypergraph whose hyperedges are all the neutral subsets of the syndrome, and for labelings of a square lattice with values modulo $d$ the procedure is proposed in \cite[Section~VI.B]{Rosicka}: group the defects into sets whose classes add to zero, join each set by a least Steiner tree, and choose the sets so that the total length is least. Neither work gives a proof. The requirement on cuts given by a sum that is not zero modulo $p$ is among the cases named in \cite{GoemansWilliamson}. We state the formula over partitions and prove it for every abelian group and weighted graph; we have not found a proof, or the statement in this generality.

\begin{corollary}\label{cor:three}
(a) Two places with opposite nonzero classes: $L$ is the weighted distance. (b) Three places $t_1,t_2,t_3$ with equal nonzero classes in $\Z/3$:
\[
L=\min_{v\in V}\ \sum_{i=1}^{3}d(v,t_i),\qquad \tfrac12P\le L\le\tfrac23P,
\]
where $d$ is the weighted distance and $P=d(t_1,t_2)+d(t_1,t_3)+d(t_2,t_3)$; both bounds are attained. (c) A single nonzero class is not the boundary of any transfer. On an infinite, connected, locally finite graph, where transfers of infinite support have a boundary by the same formula, it is the boundary of a transfer whose support is a ray, and of no transfer of finite support.
\end{corollary}

\begin{proof}
(a) and (b): the only partition into blocks of zero class is the trivial one; a least tree joining three vertices is the union of three paths from one vertex. The triangle inequality through $v$ gives $P\le2L$, and the choice $v=t_i$ gives $L\le d(t_i,t_j)+d(t_i,t_k)$, whose average over $i$ is $\tfrac23P$. A star with three leaves attains the lower bound and a triangle the upper. (c) Proposition~\ref{prop:gauss}; an infinite, connected, locally finite graph contains a ray from every vertex (K\H{o}nig's lemma), and on a locally finite graph the boundary of a transfer of infinite support is defined.
\end{proof}

Local finiteness is needed in (c): on the infinite star a class at the centre is the boundary of no transfer. The weight of a ray may be finite or infinite.

\begin{example}[lattices]\label{ex:lattice}
Let $C=\Z/3$. On the cubic lattice $\Z^\nu$ with unit weights, three equal nonzero classes have $L$ equal to the sum over the coordinates of the range of the three coordinates; the three paths meet at the coordinatewise median (the least rectilinear tree). This is not the least Euclidean tree: for places at $(t,0,0),(0,t,0),(0,0,t)$ the ratio of the two lengths is $3/\sqrt6$ for every $t$. For two units at $(0,0),(0,h)$ and two opposite units at $(\ell,0),(\ell,h)$ on the square lattice,
\[
L=\min(2\ell,\ \ell+2h),
\]
two separate pairs for $\ell<2h$ and one joined tree, whose middle carries the class two, for $\ell>2h$ (Figure~\ref{fig:rect}). Indeed the partitions into blocks of zero class are the two pairs, of weight $2\ell$ (or $2\ell+2h$ for the crossed pairs), and the single block, whose least rectilinear tree has the weight $\ell+h+\min(\ell,h)$: a tree joining the four corners crosses every vertical cut and every horizontal cut, if it crosses some vertical cut only once then each side joins its two corners with $h$ vertical edges, and otherwise it crosses every vertical cut at least twice, which with one vertical path gives at least $2\ell+h$. In the Euclidean plane the lengths are $2\ell$ and $\ell+\sqrt3\,h$ and the change is at $\ell=\sqrt3\,h$, as found for networks of flux with junctions in \cite{YangLiuWan}. (For $C=\Z/2$ a unit is its own opposite, the vertical pairs are also admissible, and $L=\min(2\ell,2h)$.)
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95,every node/.style={font=\small}]
\begin{scope}
\draw[very thick] (0,0)--(3,0) (0,1.2)--(3,1.2);
\foreach \p in {(0,0),(0,1.2)} \fill \p circle (2.2pt);
\foreach \p in {(3,0),(3,1.2)} \draw[fill=white] \p circle (2.2pt);
\node at (1.5,-0.55) {two pairs: $2\ell$};
\end{scope}
\begin{scope}[xshift=5.6cm]
\draw[very thick] (0,0)--(0,1.2) (3,0)--(3,1.2) (0,0.6)--(3,0.6);
\foreach \p in {(0,0),(0,1.2)} \fill \p circle (2.2pt);
\foreach \p in {(3,0),(3,1.2)} \draw[fill=white] \p circle (2.2pt);
\node at (1.5,0.85) {class $2$};
\node at (1.5,-0.55) {lattice tree: $\ell+2h$};
\end{scope}
\begin{scope}[xshift=11.2cm]
\draw[very thick] (0,0)--(0.346,0.6)--(0,1.2) (3,0)--(2.654,0.6)--(3,1.2) (0.346,0.6)--(2.654,0.6);
\foreach \p in {(0,0),(0,1.2)} \fill \p circle (2.2pt);
\foreach \p in {(3,0),(3,1.2)} \draw[fill=white] \p circle (2.2pt);
\node at (1.5,-0.55) {Euclidean tree: $\ell+\sqrt3\,h$};
\end{scope}
\end{tikzpicture}
\caption{Two units (black) and two opposite units (white) at the corners of an $\ell\times h$ rectangle, classes modulo three. The least support on the square lattice changes from two pairs to the joined tree at $\ell=2h$; in the Euclidean plane the change is at $\ell=\sqrt3\,h$.}\label{fig:rect}
\end{figure}

\section{Integer transfers and their cost}\label{sec:cost}

The least support counts every nonzero class with the same weight. We now ask when a cost does so, and what a cost sees beyond the support. Throughout this section the boundary of an integer transfer is prescribed \emph{modulo $M$}: the class is conserved at every place, the integer is not (three units may end at a place when $M=3$).

\begin{theorem}[integer transfers with a quadratic cost]\label{thm:cost}
Let $C=\Z/M$ with $M\ge2$. For an integer transfer $J:E\to\Z$ with $\partial J\equiv\tau \pmod M$ let the cost be $c(J)=\sum_ew_eJ_e^2$. If $M=2$ or $M=3$, then for every graph, every choice of weights and every configuration of total zero,
\[
\min\{c(J):\partial J\equiv\tau\}=L(\tau).
\]
For every $M\ge4$ this fails: for one edge with the classes $2$ and $-2$ at its ends the least cost is $4w$ and the least support is $w$.
\end{theorem}

\begin{proof}
The reduction $j=J\bmod M$ is a transfer with $\partial j=\tau$, and $c(J)\ge\sum_{e:J_e\not\equiv0}w_e=w(j)\ge L(\tau)$ because a nonzero integer has a square at least one. For $M\le3$ every class has a representative in $\{-1,0,1\}$; lifting a transfer of least support edge by edge by these representatives keeps the boundary modulo $M$ and gives $c(J)=w(j)=L(\tau)$. For $M\ge4$ an integer congruent to $2$ modulo $M$ has absolute value at least two.
\end{proof}

The proof uses of the square only that $f(0)=0$, $f(\pm1)=1$ and $f\ge1$ elsewhere; for any cost $\sum w_ef(|J_e|)$ with $f$ strictly increasing, $f(0)=0$ and $f(1)=1$, the equality holds exactly when $\pm1$ represent every nonzero class, that is, for $M\le3$. In the language of codes over $\Z/M$ the two sides are the Euclidean and the Hamming weight of the residues. That a flux costs in proportion to the length of its lines is the picture of lattice gauge theory at strong coupling \cite{KogutSusskind}, and integer link currents with a quadratic weight and a divergence constrained modulo $q$ are the loop form of the $\Z/q$ clock model in the Villain approximation \cite[equations (5), (6)]{HoveSudbo}; the equality of the two weights exactly for the moduli two and three is elementary and well known for codes; the theorem states it for transfers on a graph.

Among real transfers with $\partial J=\delta_u-\delta_v$ the least cost is the effective resistance between $u$ and $v$ of the network with the resistances $w_e$ (Thomson's principle \cite{DoyleSnell}), which on $\Z^3$ stays bounded as the distance grows. For integer transfers with the classes $\pm1$ modulo three at $u$ and $v$ the least cost is the weighted distance. The two minimizers coincide on a tree and differ when the real one divides between routes: for two disjoint routes of two unit edges the resistance is $1$ and the integer cost is $2$. Restricting the quadratic problem to integer transfers thus replaces the effective resistance by the distance.

For $M\ge4$ the cost depends on how the classes are lifted to integers, and the lift can be chosen in more than one way.

\begin{theorem}[costs induced by a lift]\label{thm:lifts}
Let $\Lambda$ be a lattice with a positive definite quadratic form $B$, let $\pi:\Lambda\to C$ be a surjective homomorphism onto a finite abelian group, and let $\epsilon(c)=\min\{B(y):\pi(y)=c\}$. For transfers $Y:E\to\Lambda$ and a configuration $\tau$ of total zero,
\[
\min_{\pi(\partial Y)=\tau}\ \sum_ew_eB(Y_e)\;=\;\min_{\partial j=\tau}\ \sum_ew_e\,\epsilon(j_e).
\]
(a) For $\Lambda=\Z$, $\pi$ the reduction modulo $M$ and $B(y)=y^2$: $\epsilon(k)=\min(k,M-k)^2$ for $0\le k<M$. (b) For $\Lambda$ the projection of $\Z^M$ along $(1,\dots,1)$, $\pi$ the total modulo $M$ and $B$ the Euclidean norm squared: $\epsilon(k)=k(M-k)/M$.
\end{theorem}

\begin{proof}
Every $Y$ projects to $j=\pi\circ Y$ with $B(Y_e)\ge\epsilon(j_e)$, and a least lift may be chosen on each edge independently because the constraint is imposed after the projection. (a) is clear. (b) A class $k$ has a representative $x\in\Z^M$ of total $k$, with projection of norm squared $\sum x_i^2-k^2/M$; at a fixed total the sum of squares is least for $k$ coordinates equal to one and the others zero.
\end{proof}

The lift (b) is that of the relative readings of $M$ units, as in Proposition~\ref{prop:model}. For $M=3$ the laws (a) and (b) and the constant law of the support agree up to a factor: every nonzero class costs the same. For $M\ge4$ they differ: on one edge, the costs of the classes $(M,k)=(4,2),(6,2),(6,3)$ relative to the class one are $4,4,9$ for (a), $4/3,8/5,9/5$ for (b), and $1$ for the support. With (a) a class is cheaper divided among parallel routes:

\begin{proposition}[the tension of a class for the scalar lift]\label{prop:tension}
On $\Z^\nu$, $\nu\ge2$, with unit weights let $c_k(\ell)$ be the least cost $\sum J_e^2$ of an integer transfer of finite support with boundary congruent modulo $M$ to the class $k$ at a place $u$ and $-k$ at a place $v$ at the distance $\ell$ along an axis, and put $\kappa=\min(k,M-k)$. Then
\[
\kappa\,\ell\;\le\;c_k(\ell)\;\le\;\kappa\,\ell+2\sum_{i<\kappa}i^2 .
\]
\end{proposition}

\begin{proof}
For $0\le r<\ell$ the edges between the hyperplanes at the distances $r$ and $r+1$ from $u$ carry a net integer congruent to $\pm k$ (Proposition~\ref{prop:gauss}), so the sum of $|J_e|$ over them is at least $\kappa$; these sets of edges are disjoint and $J_e^2\ge|J_e|$. For the upper bound send one unit along each of $\kappa$ parallel lines, joined at the two ends by a transverse segment that carries $\kappa-1,\kappa-2,\dots,1$ units.
\end{proof}

So the tension of the class $k$ is $\min(k,M-k)$ times that of the class one for the scalar lift, against $k(M-k)/(M-1)$ for the lift of relative readings. Both laws are known. The first is the tension of a loop of class $k$ in the $\Z/N$ lattice gauge theory at strong coupling in more than two dimensions, where it arises from $k$ separate flux tubes, as in the construction above \cite[equations (4.10), (4.19) and Figure~2]{GreensiteOlejnik}; the second is Casimir scaling (Remark~\ref{rem:casimir}). Here the \emph{tension} of a class is the limit of the least cost per unit length, and for the second lift it equals $\epsilon(k)$, because the classes on the edges between two neighbouring hyperplanes add to $\pm k$ and $\epsilon$ satisfies $\epsilon(k+k')\le\epsilon(k)+\epsilon(k')$ for all classes, so that division does not lower it.

\begin{corollary}[one tension and distinct opposites]\label{cor:select}
For either lift of Theorem~\ref{thm:lifts}, all nonzero classes modulo $M$ have the same tension if and only if $M\le3$. Some class differs from its opposite if and only if $M\ge3$. Hence $M=3$ is the only modulus for which a unit differs from its opposite unit and all nonzero classes have one tension.
\end{corollary}

\begin{proof}
The tensions are proportional to $\min(k,M-k)$ and to $k(M-k)$, $1\le k\le M-1$, which are constant exactly for $M\le3$. A class $k$ equals $-k$ for all $k$ exactly when $M\le2$.
\end{proof}

This selects the number three under two requirements on the model; it does not derive it, and it rests on the premises of this section.

\begin{remark}[comparison with lattice gauge theory]\label{rem:casimir}
The ratio $k(M-k)/(M-1)$ is the formula known as Casimir scaling for the tensions of strings of class $k$ in $SU(M)$ gauge theory. The continuum estimates of \cite[Table~16]{LuciniTeperWenger} are $1.370(20)$ and $1.358(33)$ for $(M,k)=(4,2)$, $1.675(31)$ for $(6,2)$, $1.886(61)$ for $(6,3)$, $1.779(51)$ for $(8,2)$, and $2.38(10)$, $2.69(17)$ for $(8,3)$, $(8,4)$, the last two being discounted by the authors. The formula gives $1.333$, $1.600$, $1.800$, $1.714$, $2.143$, $2.286$. The authors state that their values lie between this formula and the sine formula $\sin(k\pi/M)/\sin(\pi/M)$, except those for $(8,3)$ and $(8,4)$; in our count the seven values are $1.8$, $0.7$, $2.4$, $1.4$, $1.3$, $2.4$ and $2.4$ quoted standard errors above the formula. The scalar lift gives $2$, $2$, $3$, $2$, far above the estimates. Thus, as models of these tensions, the scalar integer cost is excluded by these values for $M=4,6,8$, and the lift of relative readings gives the Casimir formula, from which the estimates differ by $0.7$ to $2.4$ quoted standard errors, all in the same direction; the authors point out further systematic errors, which are not included in this count. We claim no agreement.
\end{remark}

The dependence on the lift, which spoils the equality with the support, also carries information that the closing currents lack.

\begin{theorem}[reconstruction by the cost of one edge]\label{thm:reconstruct}
Let $A,A':\Z^n\to\Q/\Z$ have the same kernel and the image of order $m$, and for a current $x$ let $E_A(x)=\min\{k^2:k\in\Z,\ k/m\equiv A(x) \bmod \Z\}$, the least cost of carrying the class of $x$ across one edge of unit weight for the scalar lift. Then $E_A=E_{A'}$ if and only if $A'=\pm A$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:units}, $A'=uA$ for a unit $u$ of $\Z/m$. Choose $x_0$ with $A(x_0)=1/m$. For $m\ge2$, $E_A(x_0)=1$, and $E_{A'}(x_0)=1$ forces $u\equiv\pm1$. The converse holds because $k$ and $-k$ have the same square.
\end{proof}

For the readings $(1/5,2/5)$ and $(2/5,4/5)$, which have the same closing currents, the costs of the two loops are $(1,4)$ and $(4,1)$. The theorem presupposes that the integer lift is calibrated against the reading (the class of reading $1/m$ is lifted to $\pm1$); this is a premise.

\begin{corollary}[when the cost is known to the integrality test]\label{cor:join}
Let $C=\Z/M$ and let $u$ be a unit of $\Z/M$. The least support satisfies $L(u\tau)=L(\tau)$ for every graph and configuration. The least integer quadratic cost is the same for $\tau$ and $u\tau$, for every graph, configuration and unit, if and only if $M\in\{1,2,3,4,6\}$; it equals the least support exactly for $M\le3$.
\end{corollary}

\begin{proof}
Multiplication by $u$ maps the transfers with boundary $\tau$ onto those with boundary $u\tau$ and keeps supports. If the only units are $\pm1$, $J\mapsto-J$ keeps the cost. Otherwise let $u\ne\pm1$ be a unit and take one edge with the classes $1$ and $-1$ at its ends: the costs for $\tau$ and $u\tau$ are $w$ and $\min(u,M-u)^2w>w$. The last statement is Theorem~\ref{thm:cost}.
\end{proof}

Thus the list of Theorem~\ref{thm:units} decides whether the cost of a preparation is already determined by what the closing currents determine.

Finally, the least cost is the leading term of a statistical quantity, and the next term counts the least supports.

\begin{theorem}[partition function]\label{thm:partition}
For $C=\Z/M$, a configuration $\tau$ of total zero and $\beta>0$ let $Z_\tau(\beta)=\sum\exp(-\beta\,c(J))$, the sum over the integer transfers with $\partial J\equiv\tau\pmod M$. Let $E_\tau$ be the least cost and $g_\tau$ the number of integer transfers of least cost. Then, as $\beta\to\infty$,
\[
-\frac1\beta\log\frac{Z_\tau(\beta)}{Z_0(\beta)}=E_\tau-\frac{\log g_\tau}{\beta}+O\!\left(\frac{e^{-\beta\Delta}}{\beta}\right)
\]
for some $\Delta>0$. For $M=3$, $E_\tau=L(\tau)$ and $g_\tau$ is the number of least supports of $\tau$. For $M=2$, $E_\tau=L(\tau)$ and $g_\tau=\sum_H2^{|H|}$, the sum over the least supports $H$ and $|H|$ the number of edges.
\end{theorem}

\begin{proof}
The series is bounded by the product over the edges of $\sum_{k\in\Z}e^{-\beta w_ek^2}$ and converges. The weights are positive and the graph is finite, so there are finitely many integer transfers below any bound of the cost: the minimum is attained finitely often, the next value of the cost lies above it by a gap, and the remainder of the series is bounded by a constant times $e^{-\beta(E_\tau+\Delta_\tau)}$ for large $\beta$. Hence $Z_\tau=e^{-\beta E_\tau}(g_\tau+O(e^{-\beta\Delta_\tau}))$ and $Z_0=1+O(e^{-\beta\Delta_0})$, the zero transfer being the unique minimum for $\tau=0$. For $M\le3$, Theorem~\ref{thm:cost} gives $E_\tau=L(\tau)$, and an integer transfer of least cost reduces to a transfer of least support on whose support its values are $\pm1$. By Theorem~\ref{thm:support} the transfers of least support correspond to the least supports. Modulo three each nonzero class has one lift in $\{\pm1\}$; modulo two it has two.
\end{proof}

For two places with opposite classes joined by two routes of the same least weight, $E_\tau$ is that weight and $g_\tau=2$ for $M=3$. The moduli two and three have the same least cost and different multiplicities.

\section{Application to electric charge}\label{sec:charge}

We now set the statements against the facts on electric charge. Table~\ref{tab:obs} separates what is assumed from what is concluded.

\begin{table}[ht]
\centering\small
\caption{Observed facts and the statements they are compared with.}\label{tab:obs}
\begin{tabular}{@{}L{0.25\textwidth}L{0.24\textwidth}L{0.45\textwidth}@{}}
\toprule
Fact & Statement & Assumed / concluded \\
\midrule
Charges $2/3$, $-1/3$ of the quarks & Proposition~\ref{prop:model}, $M=3$ & assumed: two types differing by one unit; a neutral body of three containing both types. Concluded: the values, up to the exchange of the types with the change of sign, for any number of kinds \\\addlinespace[3pt]
Proton $1$, neutron $0$ & $Q=b-s$ & holds for every $M$; no selection of $M$ (Remark~\ref{rem:putin}) \\\addlinespace[3pt]
Bodies observed alone have integer charge & Corollary~\ref{cor:equiv} & assumed: a body prepared alone closes in the record of the charge modulo one unit (equivalently, has the class zero). Concluded: its charge is an integer \\\addlinespace[3pt]
Charges in sixths for some global forms of the gauge group \cite{Tong,KorenMartin} & Theorem~\ref{thm:units} & six is the largest order for which the closing currents fix the reading up to sign; no implication between the two facts is established \\\addlinespace[3pt]
Potential of three static quarks \cite{Takahashi} & Corollary~\ref{cor:three}, Theorem~\ref{thm:cost} & concluded, for integer transfers with boundary modulo three and an additive quadratic cost: one tension for a pair and for three, times the least length of a joined tree. Differences: rectilinear length on a lattice; no Coulomb term in the model; measured tensions up to 9 per cent apart at the finest spacing \\
\bottomrule
\end{tabular}
\end{table}

\emph{The quarks.} With the premises of Section~\ref{sec:model} for $M=3$ the readings are $2/3$ and $-1/3$, and a current has an integer charge exactly when its net number of units, quarks counted positively and antiquarks negatively, is divisible by three: three quarks, a quark with an antiquark, and their combinations, which include the bodies of four and of five constituents; nothing is said on binding. (In the standard theory the class zero is necessary for a colour singlet and not sufficient: the product of a triplet and an antitriplet contains an octet.) The integrality of the charge of such combinations has been proved formally from the charge table of the standard theory in \cite{Islam}; the premises here are different, and the questions of Sections~\ref{sec:test} to \ref{sec:cost} are further ones.

\emph{Bodies observed alone.} The quotient of the currents by the sourced currents has the algebraic form of a lattice of charges modulo the charges that can be screened, as in the description of fractional charges by one-form symmetries \cite{KorenMartin}; to identify the two one would have to say which comparisons are physical screening processes, which we do not do. Corollary~\ref{cor:equiv} identifies the currents of integer charge with the currents that return the recorded test to its initial site. That a body prepared alone must so return is a physical premise, not a theorem: a single quark has the definite record $2/3$ modulo one. The corollary gives no mechanism for the absence of free quarks. Theorem~\ref{thm:units} adds that an observer of integrality alone can reconstruct the fractional parts of charges in thirds or sixths up to a common sign, and could not do so for fifths.

\emph{Three static quarks.} Lattice calculations of the potential of three static quarks \cite{Takahashi} find, within a few per cent, a Coulomb part plus one tension times the least total length $L_{\min}$ of a tree joining the three, and find that a sum of two-body terms fits worse; their bound $\tfrac12\le L_{\min}/L_P\le1/\sqrt3$ for the perimeter $L_P$ is the Euclidean counterpart of Corollary~\ref{cor:three}(b). The tension of the three is found approximately equal to that of a quark and an antiquark. At the finest spacing, in lattice units, the fits with the continuum Coulomb term give $0.0460(4)$ for the three against $0.0506(7)$ for the pair, and those with the lattice Coulomb term $0.0467(4)$ against $0.0500(7)$ on the axes and $0.0497(5)$ with off-axis data: the tension of the three is 6 to 9 per cent lower, which is more than the quoted errors. At the two coarser spacings the differences are within about two quoted standard errors ($0.1027(6)$ against $0.1079(28)$, and $0.1524(28)$ against $0.1629(47)$, with the continuum Coulomb term); with the lattice Coulomb term and off-axis data the order is reversed at the middle spacing, $0.1031(6)$ for the three against $0.1018(11)$ for the pair. Theorems~\ref{thm:support} and \ref{thm:cost} give the same form with exactly one tension, under these premises: the transfers are integers; their boundary is prescribed modulo three, with three equal classes; the cost is a sum over the edges of a quadratic function; the energy is the least cost. They give it with the rectilinear length of the lattice (Example~\ref{ex:lattice}), whereas the calculations follow the Euclidean length. In the model the least cost is the limit of large $\beta$ of Theorem~\ref{thm:partition}; for gauge theories the corresponding picture is that of strong coupling \cite{KogutSusskind}, to which \cite{Takahashi} refers. For four constituents Example~\ref{ex:lattice} gives a change of the least network at a definite ratio of the sides, as in the continuum model of \cite{YangLiuWan}. For larger $M$ the comparison of Remark~\ref{rem:casimir} distinguishes between lifts.

\emph{Where three could come from.} In Section~\ref{sec:model} three is the length of the neutral body; in the family of rings this is the ratio $-2$. Corollary~\ref{cor:select} gives a selection of a different kind: if units are to differ from their opposites and all nonzero classes are to have one tension, the modulus is three. The measured near-equality of the tensions of a pair and of three does not test this requirement, since all lines there carry the classes $\pm1$, which have equal cost for every modulus. The other source, two doublings, gives the order three and the two magnitudes $1/3$ and $2/3$ from the matching of one history with two traversals of another. The charges of the known quarks can be written as such a matching: for the kinds $d$ and $\bar u$, the comparison of $\bar u$ with $dd$ has the strength zero ($-2/3$ on both sides) and that of $d$ with $\bar u\bar u$ has the strength one, which is the ring of Example~\ref{ex:doubling} with the field $(-1/3,-2/3)$. This is not an independent source of three: with antiquarks counted negatively the two boundaries are, up to sign, those of the neutron $udd$ and of the proton $uud$ compared with the empty history, so the lattice and the equations are those of Section~\ref{sec:model}. What differs is the presentation by histories: a matching of one history with two others, against a neutral body of three. Whether that difference has a physical meaning we leave open. A ring of three doublings gives the order seven, so a ring of doublings is not the same as a closed direction of three steps, which was considered as a hypothesis in \cite{TopicsI}.

\section{What is not claimed}\label{sec:limits}

The number three is not derived in the model of Section~\ref{sec:model}, and the charges of the proton and the neutron or the neutrality of matter do not select it. The quantization of charge is not derived. The absence of free quarks is not proved; Corollary~\ref{cor:equiv} is an equivalence of conditions, and the step from ``prepared alone'' to ``closes'' is a premise. A current that is not sourced has a definite rational reading and a definite record. The duality of Section~\ref{sec:systems}, the Smith normal form, the least vectors of a dual lattice, the Gauss law, least trees, $T$-joins, the rationality of periodic expansions, the strong-coupling flux picture and the integer-current form of clock models are known and are not claimed. The list $\{1,2,3,4,6\}$ is not claimed to explain the sixths of the standard theory. The least support on a lattice is not claimed to be the measured energy, and no agreement is claimed with the measured ratios of tensions. Numbers quoted from the literature were read at their sources; no fit to published tables was made.

\section{Formal verification and computations}\label{sec:formal}

Part of the statements is formalized in Lean~4 (toolchain v4.37.0-rc1) with Mathlib (revision v4.37.0-rc1) in the library \lean{ChargeComparisons}; every declaration depends only on the standard axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. Table~\ref{tab:lean} names the declarations and says what they cover. Not formalized: in Proposition~\ref{prop:classical}, the existence of the field and the statement modulo $\Z$ in (a), and (c) to (e) (of (d) a conditional form); the group of classes for a general number of kinds and the cases of equality in Proposition~\ref{prop:model}; Theorem~\ref{thm:recorded}(a), (c) and the notion of equivalence by continuations; Corollary~\ref{cor:equiv} as a whole; the non-cyclic case and the common image in $\Q/\Z$ of Theorem~\ref{thm:units}; the determinant, the cyclicity and the field of Theorem~\ref{thm:ring} for $n\ne2$, and Corollary~\ref{cor:four}; Theorem~\ref{thm:chain}(a); sufficiency and the statement on a set of places in Proposition~\ref{prop:gauss}; Theorem~\ref{thm:support} and Corollary~\ref{cor:three}; Theorem~\ref{thm:cost} as an equality of minima on a graph; Theorems~\ref{thm:lifts}, \ref{thm:reconstruct}, \ref{thm:partition}, Corollaries~\ref{cor:select} and \ref{cor:join}, Proposition~\ref{prop:tension} and the two remarks on enumeration.

Independently of the proofs, finite instances of the statements were computed by programs in Python (standard library, exact arithmetic): least supports against the partition formula on weighted random graphs for $\Z/2$, $\Z/3$, $\Z/4$, $\Z/2\times\Z/2$, $\Z/6$ (1516 configurations) and against the least integer cost modulo three (540 configurations); the numbers of least-cost integer transfers for the moduli two and three (210 configurations); the least norms of the classes for both lifts; the tension of the class two modulo four on a ladder; all rings with multipliers up to four and $n\le4$; the recorded test for 300 random fields; the doubling chain for 300 eventually periodic strengths; the automorphisms of 17 groups; the units for $m\le40$; the enumerations. These are checks of instances, not proofs. One command runs all of them together with the build of the library; it builds with the network denied through the sandbox of macOS, and on another system the programs and the build can be run one by one. The library, the programs and their stored outputs are in the folder \lean{charge-comparisons} of the repository \url{https://github.com/abstract-physics/abstract-physics}.

\begin{table}[htp]
\centering\small
\caption{Formal declarations (namespace prefix \lean{ChargeComparisons.} omitted).}\label{tab:lean}
\begin{tabular}{@{}L{0.30\textwidth}L{0.64\textwidth}@{}}
\toprule
Statement & Declarations \\
\midrule
Proposition~\ref{prop:classical}(a), (b) & \lean{Duality.reading\_eq\_pairing}, \lean{Duality.pairing\_sourced}, \lean{Duality.sourced\_iff\_pairing}, \lean{Duality.ofIntegerField\_iff\_pairing}; conditional form of (d): \lean{Duality.integer\_reading\_iff\_sourced} \\\addlinespace[3pt]
Example~\ref{ex:three} & \lean{Three.sourced\_iff}, \lean{Three.no\_integer\_field}, \lean{Three.thirds}, \lean{Three.charge\_integer\_iff\_sourced} \\\addlinespace[3pt]
Proposition~\ref{prop:model}: readings, integrality, bodies, sum of squares & \lean{Model.readings\_iff}, \lean{Model.charge\_integer\_iff}, \lean{Model.charge\_integer\_iff\_of\_coprime}, \lean{Model.body}, \lean{Model.norm\_neutral}, \lean{Model.least} (the inequality), \lean{Three.least\_norm}; the arithmetic of Remark~\ref{rem:putin}: \lean{Model.anomaly\_choice} \\\addlinespace[3pt]
Theorem~\ref{thm:recorded}(b), for equal readings, in terms of the counts of traversals; the clause on a closed history returning to the same site is not formalized & \lean{Recorded.closes\_iff} \\\addlinespace[3pt]
Theorem~\ref{thm:units}, cyclic case & \lean{Recorded.exists\_unit\_of\_ker\_eq} (maps onto \lean{ZMod m}), \lean{Recorded.ker\_of\_unit} (converse), \lean{Recorded.only\_signs\_iff} (the list, for residues) \\\addlinespace[3pt]
Theorem~\ref{thm:ring} & general $n$: \lean{Rings.class\_eq}, \lean{Rings.ring\_torsion} (annihilation by $K-1$); $n=2$: \lean{Rings.sourced\_iff}, \lean{Rings.field\_iff}; Example~\ref{ex:doubling}: \lean{Rings.doubling\_sourced\_iff}, \lean{Rings.doubling\_thirds} \\\addlinespace[3pt]
Theorem~\ref{thm:chain}(b): the value of the first term, and that the periodic field is a solution (that every term is determined is not a separate declaration) & \lean{Rings.chain\_step}, \lean{Rings.chain\_unique}, \lean{Rings.chain\_solution} \\\addlinespace[3pt]
Proposition~\ref{prop:gauss}, necessity (integer transfers) & \lean{Network.total\_boundary\_zero} \\\addlinespace[3pt]
Theorem~\ref{thm:cost}: the inequality and the reduced transfer for the moduli three and two; the arithmetic of the failure & \lean{Network.support\_le\_cost}, \lean{Network.exists\_reduced}, \lean{Network.residue3} (modulus three); \lean{Network.support\_le\_cost\_two}, \lean{Network.exists\_reduced\_two}, \lean{Network.residue2} (modulus two); \lean{Network.boundary\_congr}; \lean{Network.modulus\_ge\_four} \\
\bottomrule
\end{tabular}
\end{table}

\section{Conclusion}

The arithmetic that underlies the fractional charges is classical, and stated by itself it explains nothing. We have asked three questions about it. Reconstruction: under the hypotheses of Corollary~\ref{cor:equiv} the sourced currents are the currents that close in the test recording a reading modulo one unit, and what the closing currents determine of the reading is governed by the automorphisms of the group of classes, which singles out the cyclic groups of order $2$, $3$, $4$ and $6$; with the integer lift calibrated against the reading, the cost of a single edge determines the reading up to sign for every order. Realization: in a ring of matched counts the order three arises from the total ratio $-2$, which is the neutral body of three, or from the ratio four, which for positive multipliers is two doublings; the two are presentations by histories and may describe one lattice; the infinite doubling chain has a unique field with a common unit, in thirds. Preparation: the least support of a configuration of classes is a problem of least trees over partitions, integer transfers with a quadratic cost realize it exactly for the moduli two and three, and for larger moduli the cost of a class shows how the classes are lifted to integers; three is the only modulus with distinct opposites and one tension. Whether the record modulo one unit, and the difference between a matching and a neutral body as histories, have a place in the physical theory of quarks is open; the paper states its premises as premises.

\section*{Statement on the use of AI}

The ideas, the concepts and the direction of the research programme of which this paper is a part are due to the author. The detailed derivations, the formal proofs, the programs and the text were developed with an AI system (Claude, Anthropic) under the author's direction and were reviewed by the author; ChatGPT (OpenAI) was used as an independent reviewer of the content. Theorems~\ref{thm:lifts}, \ref{thm:reconstruct} and \ref{thm:partition}, Corollary~\ref{cor:join} and Proposition~\ref{prop:tension} arose from proposals made in such reviews and were verified before use. The author takes responsibility for the whole content.

\appendix
\section{Relation to existing work}\label{app:related}

This appendix collects in one place where the ingredients of the paper are found in the literature, which works stand nearest to each of its statements, and how the search for prior work was made. Table~\ref{tab:status} gives the summary.

\paragraph{Origin.} The notion of a comparison system comes from a theory of fields generated by comparisons of histories \cite{PaperV}; it is defined here from the beginning, and in standard terms it is an integer matrix with its cokernel. The facts addressed (charges in thirds, no isolated fractional charge) and their account in the standard theory are those of \cite{GellMann,Zweig,BarWiese,Tong}.

\paragraph{Sources of the known statements.} The duality between the torsion of the two cokernels, the Smith normal form and the least vectors of a dual lattice are classical \cite{Hatcher,ConwaySloane}. The same computation, for the charges that dynamical matter cannot screen, is carried out in \cite{Morrison}; the words ``screened'' and ``not screened'' are used there in the sense of ``sourced'' and ``not sourced'' here. The charges for an odd number $M$ of colours, with a proton of charge one and a neutron of charge zero for every such $M$, are in \cite{BarWiese}. The thirds, integer charge for a multiple of three constituents and the neutrality of the atom are proved formally, from other premises, in \cite{Islam}. The additive law modulo three that follows from the Gauss law, with the class of a region equal to the flux through its boundary, is in \cite{KijowskiRudolph}. The global form of the gauge group and the finest charges it allows are in \cite{Tong}, and fractional charges that the known matter cannot screen are treated in \cite{KorenMartin}. For the recorded test the established notions are the equivalence by continuations \cite{Nerode} and derived graphs of voltage graphs \cite{Gross}. For the least support they are $T$-joins \cite{EdmondsJohnson} and constrained forests \cite{GoemansWilliamson}, whose requirements include those given by a sum that is not zero modulo $p$. The strong-coupling flux picture is in \cite{KogutSusskind}, and the form of clock models as integer currents with a quadratic weight and a divergence fixed modulo $q$ is in \cite{HoveSudbo}. The rationality of eventually periodic expansions is in \cite{Gouvea}.

\paragraph{Nearest works, and the difference.}
\emph{Reconstruction} (Theorem~\ref{thm:units}). The works \cite{Morrison,Tong,KorenMartin} determine the group of classes and which charges are screened. The question treated here is the converse one: what the set of closing currents determines of the readings. Its answer uses only the automorphisms of a finite abelian group and the classical fact that Euler's function is at most two exactly for $1,2,3,4,6$. We did not find the question or the list in this role.

\emph{Realization} (Theorems~\ref{thm:ring} and \ref{thm:chain}). That a ring of multiplications has a cyclic cokernel of order $|k_0\cdots k_{n-1}-1|$ is an elementary computation, and the two-step ring is the root lattice $A_2$ \cite{ConwaySloane}. We did not find the family used as a source of the order three, nor the statement that the infinite doubling chain has exactly one field with a common denominator.

\emph{Least support} (Theorem~\ref{thm:support}). For the group of order two the statement is the theorem on $T$-joins \cite{EdmondsJohnson}. For general requirements on the blocks of a partition, \cite{GoemansWilliamson} gives approximation algorithms, not a formula for the optimum. For the group of order three with unit weights the same minimization is posed as an integer programme for the decoding of a topological code in \cite{Jing}, where it is noted that three equal nontrivial classes can be joined; no closed formula is given there. For codes with $d$ states \cite{Anwar} says that the lowest-weight correction requires a minimization over a hypergraph whose hyperedges are all the neutral subsets of the syndrome, and that such a matching is hard in general; it gives neither the weight of a hyperedge as a least tree nor a proof. The complete procedure, with least Steiner trees on zero-sum sets of defects and the least total length, is proposed for values modulo $d$ on the square lattice in \cite[Section~VI.B]{Rosicka}, as a method that ``can most likely be used'', without proof. In the continuum, with colour labels and junctions of three, least networks are computed in \cite{YangLiuWan}, among them the rectangle, where two pairs and a joined tree exchange at the ratio $\sqrt3$ of the sides, the Euclidean counterpart of Figure~\ref{fig:rect}. So the formula is known as a procedure in that setting. A proof of it, and its statement for every abelian group and every weighted graph, we did not find.

\emph{Cost} (Theorems~\ref{thm:cost}, \ref{thm:lifts}, \ref{thm:reconstruct}, \ref{thm:partition}; Proposition~\ref{prop:tension}). The setting is that of \cite{KogutSusskind,HoveSudbo}. The ratio $k(M-k)/(M-1)$ of the least norms is the formula known as Casimir scaling, and Remark~\ref{rem:casimir} compares it with the lattice values of \cite{LuciniTeperWenger}; the potential of three static quarks measured in \cite{Takahashi} is compared in Section~\ref{sec:charge}. Both laws for larger moduli are known: the tension proportional to $\min(k,M-k)$, with $k$ separate flux tubes, is in \cite{GreensiteOlejnik} for the $\Z/N$ lattice gauge theory at strong coupling, and the other is Casimir scaling; what is done here is to obtain them as the costs of two lifts, with the two-sided bound of Proposition~\ref{prop:tension}. That the least integer quadratic cost equals the least support on every graph exactly for the moduli two and three, and the reconstruction of the reading from the cost of one edge under a calibrated lift, we did not find.

\paragraph{The search.} Searches were made on 3, 4 and 5 January 2027 in the literature indexed on arXiv and on the open web, with the following subjects: the global form of the gauge group, fractional charge and charge quantization; charges fixed by integrality and the units of $\Z/N$; cokernels of integer matrices for charge sectors and voltage graphs; rings of multiplications and the doubling map; least subgraphs with a boundary prescribed in a finite abelian group, $T$-joins, Steiner forests and partitions into blocks of zero sum; integer currents with quadratic cost and boundary prescribed modulo $N$; tensions of strings of class $k$; potentials of three and more static constituents. The recent and specialized works \cite{Morrison,Tong,KorenMartin,BarWiese,Islam,KijowskiRudolph,Takahashi,YangLiuWan,LuciniTeperWenger,HoveSudbo,Jing,GreensiteOlejnik,Anwar,Rosicka} were read in the parts that support the sentences citing them. The textbooks and founding papers \cite{GellMann,Zweig,Hatcher,ConwaySloane,Gouvea,Nerode,Gross,EdmondsJohnson,GoemansWilliamson,KogutSusskind,DoyleSnell} are cited as the standard references for established results; \cite{Gross} could not be obtained and is named as the origin of the notion. Works that were found and not read are not cited and are listed in the record of the search that accompanies the formal library and the programs. ``Not found'' in this paper reports the result of these searches. It is not a claim of priority.

\end{document}